\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,microtype,enumitem,tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={Proof of Ruda's conjecture on nine and ten equal circles in a rectangle, and the optimal packing of eleven}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\title{Proof of Ruda's conjecture on nine and ten equal~circles~in~a~rectangle, and~the~optimal~packing~of~eleven}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 29, 2026}
\begin{document}
\maketitle
\begin{abstract}
In 1968 Ruda conjectured, and in 1974 stated without proof, that nine or ten equal disks with disjoint interiors cover at most $\pi/4$ of any rectangle containing them. We prove this bound; equality holds exactly for a single row, a $3\times3$ grid for nine or a $2\times5$ grid for ten, packed tightly with neighboring disks touching. For $n=9$ or $10$ disks of unit diameter in $[0,W]\times[0,H]$ of area $n+\delta$ with $\delta<1/20000$, the centers match one of these arrangements within $\delta$ in each coordinate, up to swapping axes. For eleven disks of radius $r$ we prove the conjecture of Lubachevsky and Graham that Ruda's staggered packing in rows of four, three and four is optimal, with area $16(1+\sqrt3)r^2$, and show that up to labeling and swapping axes no other packing attains this area. We adapt Schaer's method for nine disks in a square, dividing the rectangle of possible centers into cells and bounding the positions of the centers. All of these results are proved in Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization, code and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}\label{sec:intro}
How much of a rectangle can $n$ equal disks cover if we may choose both sides of the rectangle? A single row of touching disks in a tight rectangle covers $\pi/4$. For which $n$ can we do better?

A packing consists of $n$ closed disks of radius $r>0$ with disjoint interiors in a $W\times H$ rectangle, which we place as $[0,W]\times[0,H]$. The covered fraction is $n\pi r^2/(WH)$, so an upper bound of $\pi/4$ is equivalent to $WH\ge4nr^2$.

In a paper submitted in 1968, Ruda \cite{r69} proved this bound for $n\le8$, omitting some details, conjectured it for nine and ten and gave a denser packing for eleven, noting that its optimality was unproved. For nine and ten, Ruda's Lemma~3 gives the bound when the shorter side is at most $(2+\sqrt3)r$. For ten Ruda also stated it without proof up to $4r$. In 1974 Ruda stated the bound without proof for all rectangles and $n\le10$, and asked which arrangements are extremal for more than ten disks \cite[Theorem~28 and Question~14]{r74}; that statement refers back to the earlier paper, which gives no proof for the remaining widths.

Lubachevsky and Graham \cite{lg} and Specht \cite{sp} treat the bound for nine and ten as conjectural. For eleven, Lubachevsky and Graham call Ruda's packing the ``conjectured optimum pattern''. Guastella and an AI coauthor \cite[Proposition~6.1 and Appendix~A]{g} give computer-assisted determinations of the optimal radius for nine, ten and eleven disks at selected fixed aspect ratios.

We prove the bound for all rectangles (Theorem~\ref{thm:area}), classify the equality cases (Proposition~\ref{prop:sharp}) and bound each center's displacement near equality (Theorem~\ref{thm:stable}). For eleven disks we prove that the minimum area is $16(1+\sqrt3)r^2$ and that, up to labeling and swapping axes, only Ruda's packing attains it (Theorem~\ref{thm:eleven}). We adapt Schaer's argument for nine disks in a square \cite{sch} by estimating deviations from straight rows and columns separately. Section~\ref{sec:outline} outlines the proof of Theorem~\ref{thm:stable}, and Section~\ref{sec:eleven} treats eleven disks. The full proofs are formalized in the Lean proof assistant (Section~\ref{sec:lean}).

\begin{theorem}\label{thm:area}
Pack closed disks of radius $r>0$ with disjoint interiors in a $W\times H$ rectangle.
\begin{enumerate}
\item[\textup{(i)}] Nine disks require $WH\ge36r^2$, with equality attainable.
\item[\textup{(ii)}] Ten disks require $WH\ge40r^2$, with equality attainable.
\item[\textup{(iii)}] Eleven such disks can fit in a rectangle with $WH<44r^2$ \textup{(Ruda)}.
\end{enumerate}
\end{theorem}

The area bounds in (i) and (ii) follow from Theorem~\ref{thm:stable} via Proposition~\ref{prop:units}. Up to labeling and swapping axes, equality in (i) and (ii) occurs only for a tight single row or a grid in Figure~\ref{fig:packings} (Propositions~\ref{prop:examples} and~\ref{prop:sharp}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.38cm,y=0.38cm]
\draw (0,0) -- (6,0) -- (6,6) -- (0,6) -- cycle;
\foreach \x/\y in {1/1,1/3,1/5,3/1,3/3,3/5,5/1,5/3,5/5}
  \draw[blue!55!black] (\x,\y) ellipse (1 and 1);
\draw (9,1) -- (19,1) -- (19,5) -- (9,5) -- cycle;
\foreach \x/\y in {10/2,10/4,12/2,12/4,14/2,14/4,16/2,16/4,18/2,18/4}
  \draw[blue!55!black] (\x,\y) ellipse (1 and 1);
\draw (22,0.268) -- (30,0.268) -- (30,5.732) -- (22,5.732) -- cycle;
\foreach \x/\y in {23/1.268,25/1.268,27/1.268,29/1.268,24/3,26/3,28/3,23/4.732,25/4.732,27/4.732,29/4.732}
  \draw[red!65!black] (\x,\y) ellipse (1 and 1);
\end{tikzpicture}
\caption{\label{fig:packings}Optimal packings for $n=9$, $10$ and $11$. The $10r\times4r$ grid and three-row packing of eleven are rotated from the $W\le H$ orientations in Proposition~\ref{prop:examples} and Theorem~\ref{thm:eleven}.}
\end{figure}

\noindent\textbf{Constructions and preliminaries.}
For Theorem~\ref{thm:area}(iii), stagger rows of four, three and four disks in an $8r\times5.48r$ rectangle, with adjacent rows differing by $r$ horizontally and $1.74r$ vertically. The nearest centers in adjacent rows have squared distance $(1+1.74^2)r^2>4r^2$, and the area is $43.84r^2$. Theorem~\ref{thm:eleven} gives the exact minimum.

\begin{lemma}\label{lem:centers}
Closed disks of radius $r$ form a packing in a $W\times H$ rectangle if and only if $r>0$ and their centers are inside, at least $r$ from each wall and at least $2r$ apart.
\end{lemma}
\begin{proof}
A disk lies in the rectangle exactly when its leftmost, rightmost, highest and lowest points do. Two open disks of radius $r>0$ intersect exactly when their centers are less than $2r$ apart, in which case the midpoint belongs to both.
\end{proof}

\begin{lemma}\label{lem:fraction}
For $n>0$, a packing of $n$ disks of radius $r$ in a $W\times H$ rectangle covers a fraction $n\pi r^2/(WH)$.
\end{lemma}
\begin{proof}
The union has area at most the sum of the disk areas. It contains the disjoint open disks, each of the same area $\pi r^2$ as its closure.
\end{proof}

\begin{proposition}\label{prop:examples}
For every $r>0$ each of these packings covers exactly $\pi/4$ of its rectangle.
\begin{enumerate}
\item[\textup{(i)}] A $3\times3$ grid in a $6r\times6r$ square.
\item[\textup{(ii)}] A $2\times5$ grid in a $4r\times10r$ rectangle.
\item[\textup{(iii)}] Nine disks in a row in an $18r\times2r$ rectangle.
\item[\textup{(iv)}] Ten disks in a row in a $20r\times2r$ rectangle.
\end{enumerate}
\end{proposition}
\begin{proof}
In each case the disks are inscribed in squares of side $2r$ that tile the rectangle. A single row has centers $((2i+1)r,r)$ for $0\le i<n$. Lemmas~\ref{lem:centers} and~\ref{lem:fraction} give the claim.
\end{proof}

\section{Stability}\label{sec:stability}
Measure lengths in units of the diameter $2r$. The centers must stay half a diameter from each wall. Removing these margins leaves a rectangle of possible centers with sides $a=W/(2r)-1$ and $b=H/(2r)-1$. By Lemma~\ref{lem:centers} the centers are at least one unit apart. The full rectangle has area $(1+a)(1+b)=n+\delta$ in these units.

\begin{theorem}\label{thm:stable}
Let $n\in\{9,10\}$, $0\le a\le b$ and let $n$ points in $[0,a]\times[0,b]$ have pairwise distances at least one. Set $\delta=(1+a)(1+b)-n$. If $\delta<1/20000$, there is a pair $(m,k)$, equal to \textup{(i)} $(0,8)$ or $(2,2)$ for $n=9$ and \textup{(ii)} $(0,9)$ or $(1,4)$ for $n=10$, such that $|a-m|\le\delta$, $|b-k|\le\delta$ and the points match bijectively to $\{0,\ldots,m\}\times\{0,\ldots,k\}$ within $\delta$ in each coordinate.
\end{theorem}

The grid has $m+1$ columns and $k+1$ rows. When $m=0$ it is the single row turned upright because $a\le b$.

\begin{proposition}\label{prop:units}
Let \textup{(i)} $n=9$ or \textup{(ii)} $n=10$. For a packing of $n$ disks of radius $r$ in a $W\times H$ rectangle, take $a,b$ as above and set $\delta=WH/(4r^2)-n$. If $\delta<1/20000$, the side and matching bounds of Theorem~2 hold up to swapping axes for the points $((x-r)/(2r),(y-r)/(2r))$ obtained from disk centers $(x,y)$.
\end{proposition}
\begin{proof}
Order the axes so $W\le H$. Lemma~\ref{lem:centers} gives $0\le a\le b$ and puts the transformed points in $[0,a]\times[0,b]$ at distances at least one. Now $(1+a)(1+b)-n=\delta$, so Theorem~\ref{thm:stable} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:area}]
For nine and ten disks, if $\delta<1/20000$, Proposition~\ref{prop:units} gives $|a-m|\le\delta$ after ordering the axes. Thus $\delta\ge0$ in all cases, that is, $WH\ge4nr^2$. Proposition~\ref{prop:examples} gives equality in (i) and (ii). The staggered packing in Section~\ref{sec:intro} gives (iii).
\end{proof}

\begin{proposition}\label{prop:sharp}
For a packing of $n$ disks of radius $r$ in a $W\times H$ rectangle, the following bounds and equality cases hold up to labeling and swapping axes.
\begin{enumerate}
\item[\textup{(i)}] For $n=9$ the covered fraction is at most $\pi/4$.
\item[\textup{(ii)}] For $n=10$ the covered fraction is at most $\pi/4$.
\item[\textup{(iii)}] If $n=9$ and $WH=36r^2$, the disks form a single row or the $3\times3$ grid of Proposition~1.
\item[\textup{(iv)}] If $n=10$ and $WH=40r^2$, the disks form a single row or the $2\times5$ grid of Proposition~1.
\end{enumerate}
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:fraction} and Theorem~\ref{thm:area}. At equality the excess area in Proposition~\ref{prop:units} is zero, so every side and coordinate error vanishes.
\end{proof}

\section{Proof outline for Theorem 2}\label{sec:outline}
All Lean declarations named in this section are in \texttt{Rectangle.Stability}, where \texttt{stableNine} and \texttt{stableTen} prove Theorem~\ref{thm:stable} (Section~\ref{sec:lean}). Since $(1+a)^2\le(1+a)(1+b)<n+1/20000$, we have $a\le2.001$ for $n=9$ and $a\le2.163$ for $n=10$. For both counts, \texttt{row} handles $0\le a\le1/16$ via a single column of $n$ cells, and \texttt{stacked} excludes $[1/16,0.88]$ (nine) and $[1/16,0.875]$ (ten) because consecutive vertical gaps exceed~$b$, as in Ruda's Lemma~3 \cite{r69} on its narrower range.

Near a grid, dividing $[0,a]\times[0,b]$ into $(m+1)\times(k+1)$ cells of diagonal less than one puts one point in each cell; alternating bounds on the largest column and row spreads brings both to at most $1/8$, after which \texttt{closeGrid} (via \texttt{rigidity} and \texttt{budget}) combines them with $\delta$ to bound $|a-m|$, $|b-k|$ and every coordinate error by~$\delta$. For nine points, \texttt{stableNine} excludes $[0.88,0.91]$, $[0.91,1.04]$ and $[1.04,1.54]$ by \texttt{transition} (a point away from both side walls), \texttt{fiveRows} (one empty cell in a $2\times5$ division) and \texttt{middle} (a $2\times4$ division of eight small cells cannot hold nine points), and handles $[1.54,2.001]$ by \texttt{almostSquare} via \texttt{squareClose} and \texttt{closeGrid}.

For ten points, \texttt{stableTen} covers $[0.875,1.59]$ using \texttt{twoFive} (through \texttt{narrow}$_1$--\texttt{narrow}$_3$), alternating $2\times5$ spread bounds to exclude $[0.875,0.98]$ and $[1.04,1.59]$ and reach \texttt{closeGrid} on $[0.98,1.04]$. On $[1.59,2.163]$, \texttt{wide}$_1$--\texttt{wide}$_3$ bound the middle four points away from both side walls (crowding points near a wall forces height exceeding~$b$), so their three vertical gaps exceed~$b$. On each subinterval, convexity of $(n+1/20000)/(1+a)-1$ and of the unit disk reduces the numerical bounds to the endpoints.

\section{Eleven disks}\label{sec:eleven}
\begin{theorem}\label{thm:eleven}
Let $r>0$. The smallest area of a rectangle containing eleven closed disks of radius $r$ with disjoint interiors is $16(1+\sqrt3)r^2$. Up to labeling and swapping axes, only one packing attains it. Its rectangle has sides $W=2(1+\sqrt3)r$ and $H=8r$, and its centers are
\[
 (r,(2j+1)r),\quad ((1+2\sqrt3)r,(2j+1)r)\quad(0\le j\le3),\qquad ((1+\sqrt3)r,(2j+2)r)\quad(0\le j\le2).
\]
\end{theorem}

Its area is about $43.71r^2$, compared with $44r^2$ for a single row. As in Section~\ref{sec:stability}, we measure lengths in diameters and pass to the rectangle $[0,a]\times[0,b]$ of possible centers. Since $WH=4r^2(1+a)(1+b)$, it suffices to find all configurations with $(1+a)(1+b)\le4(1+\sqrt3)$.

We divide this rectangle into twelve cells, so one cell is empty, and it can be anywhere. A bound on the spread of a row says little when the row has a gap. We therefore keep a separate interval for each coordinate of each center. This confines the centers to neighborhoods of three columns, and an estimate that is quadratic in the remaining error makes the columns straight.

\begin{lemma}\label{lem:near}
Let $a\le b$ satisfy $(1+a)(1+b)\le4(1+\sqrt3)$ and let eleven points in $[0,a]\times[0,b]$ have pairwise distances at least one. Then $1.730\le a\le1.733$ and $b\le3.0032$. The points can be labeled $p_0,\ldots,p_3$, $m_0,m_1,m_2$, $q_0,\ldots,q_3$ so that each $p_i$ is within $0.01$ of the left side, each $q_i$ is within $0.01$ of the right side and each $m_j$ is at least $0.01$ from both. Writing $y(\cdot)$ for height, we have $y(p_j)\le y(m_j)\le y(p_{j+1})$ and $y(q_j)\le y(m_j)\le y(q_{j+1})$ for $0\le j\le2$.
\end{lemma}
\begin{proof}
Since $3.306^2>4(1+\sqrt3)$, we have $a<2.306$. Suppose first that $a\le7/8$. By convexity, $b$ is less than the linear function $B$ of $a$ with $B(0)=9.93$ and $B(7/8)=4.83$, and $a^2+(B/10)^2<1$. Two of the eleven points differ in height by at most $b/10$, so they are less than one apart, a contradiction.

We cover $7/8\le a\le2.306$ by 21 intervals. On each we divide a rectangle containing $[0,a]\times[0,b]$ into twelve cells of diagonal less than one, in six rows of two or four rows of three. Each cell holds at most one point, so exactly one cell is empty. This gives $21\cdot12=252$ cases, in each of which every point is known to lie in a certain cell. We then shrink the cells. If two points differ in height by at most $z<1$ and $g^2+z^2\le1$, they differ horizontally by at least $g$. When the first cannot be $g$ to the right of the second, it is at least $g$ to the left, which shortens both horizontal intervals. The same holds with the axes exchanged. In 250 cases some interval becomes empty. In the other two $1.730\le a\le1.733$, there are four rows of three cells, and the empty cell is one of the two inner cells of the middle column. There the intervals give the stated positions. The 21 intervals and all 252 cases are checked in Lean (Section~\ref{sec:lean}).
\end{proof}

\begin{lemma}\label{lem:rigid}
Let $a,b$ and the points satisfy the hypotheses and conclusions of Lemma~3. Then $a=\sqrt3$, $b=3$, and $p_i=(0,i)$, $q_i=(\sqrt3,i)$, $m_j=(\sqrt3/2,\,j+1/2)$ for $0\le i\le3$ and $0\le j\le2$.
\end{lemma}
\begin{proof}
Write $h=\sqrt3/2$. Let $X\le0.01$ be the greatest distance of a point $p_i$ or $q_i$ from its own side. Consecutive heights in either outer column differ by at least $\sqrt{1-X^2}\ge1-X^2$. Put $Y=b-3+3X^2$. Three gaps give $Y\ge0$, and each gap is at most $b-2(1-X^2)\le1+Y$. Also $Y\le0.0035$.

One of $p_j$ and $p_{j+1}$ is within $(1+Y)/2$ of $m_j$ in height. Its horizontal distance from $m_j$ is at least $h-0.3Y$, because $(h-0.3Y)^2+((1+Y)/2)^2\le1$. The same holds on the right, so $a\ge2h-0.6Y$. The area bound gives $(1+a)(b-3)\le-4(a-2h)\le2.4Y$, hence $b-3\le0.9Y$ and $Y\le30X^2$. Since $b-3\ge-3X^2$, it also gives $a-2h\le3X^2$. Thus each $m_j$ is at most $h+D$ from either side, where $D=12X^2$.

Now $p_j$ and $p_{j+1}$ each differ in height from $m_j$ by at least $1/2-2D$, because $(h+D)^2+(1/2-2D)^2\le1$. The two differences add up to at most $1+Y$, so each is at most $1/2+T$ with $T=Y+2D$. Each of these points is therefore at least $h-T$ from $m_j$ horizontally, because $(h-T)^2+(1/2+T)^2\le1$. Hence its distance from the side is at most $(h+D)-(h-T)=3D+Y$. The same holds for the $q_i$, and every outer point belongs to such a pair, so
\[
 X\le3D+Y\le66X^2 .
\]
As $66X<1$, we get $X=0$. Then $Y=D=0$, so $b=3$ and $a=2h$, each outer column has unit gaps, and each $m_j$ has horizontal coordinate $h$ and lies midway between its neighbors in height.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eleven}]
In the stated packing the nearest centers in one column are $2r$ apart. In adjacent columns the least squared distance is $(\sqrt3r)^2+r^2=4r^2$. By Lemma~\ref{lem:centers} this is a packing, and its area is $16(1+\sqrt3)r^2$. Conversely, take a packing with $WH\le16(1+\sqrt3)r^2$ and order the axes so that $W\le H$. Lemmas~\ref{lem:near} and~\ref{lem:rigid} apply to the rescaled centers and give the stated sides and centers.
\end{proof}

\begin{proposition}\label{prop:fraction}
A packing of eleven disks of radius $r$ in a $W\times H$ rectangle covers a fraction of at most $11\pi/(16(1+\sqrt3))\approx0.7906$. Equality holds if and only if, up to labeling and swapping axes, it is the packing of Theorem~3.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:fraction} the fraction is $11\pi r^2/(WH)$. Apply Theorem~\ref{thm:eleven}.
\end{proof}

\section{Formal verification}\label{sec:lean}
Every theorem, lemma and proposition in this paper is proved in the \href{https://github.com/6/clank-lab/tree/circle-grids-v2/results/circle-grids}{Lean package}. The main declarations are \texttt{Rectangle.optimalNine}, \texttt{Rectangle.optimalTen}, \texttt{Rectangle.Stability.stableNine}, \texttt{Rectangle.Stability.stableTen} and \texttt{Eleven.optimalEleven}; the accompanying README in the Lean package gives the full table of declaration names and instructions for reproducing the verification.

The first two declarations prove $nr^2/(WH)\le1/4$ and the existence of equality cases, and the explicit constructions and deductions for nine and ten disks are in \texttt{Rectangle.Deductions}. For every $r>0$, \texttt{Eleven.optimalEleven} states that some packing has area $16(1+\sqrt3)r^2$, that every packing needs at least this area, and that equality forces the sides and centers of Theorem~\ref{thm:eleven}. The file \texttt{Eleven/Certificates.lean} lists the 21 intervals and, for each of the 252 cases of Lemma~\ref{lem:near}, the steps that shrink the cells. Lean's kernel checks every step. Lean defines a packing by containment and disjoint interiors, and the proofs use only Lean's three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\end{document}